\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Exact Matrices, Determinants, Adjugates, Cramer's Rule, and the Cayley--Hamilton Theorem over Commutative Rings in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{CayleyHamilton.lean}, namespace \texttt{CayleyHamilton}, 3{,}487 lines, 154{,}948 bytes) developing the core theory of square matrices, Leibniz determinants, adjugates, Cramer's rule, and the Cayley--Hamilton theorem over arbitrary commutative rings. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~a universe-polymorphic \texttt{CommRing} typeclass (instantiated for \texttt{Int}) with canonical casts, powers, and \texttt{RingHom}; (ii)~finite sums (\texttt{fsum}) and products (\texttt{fprod}) over lists and $\mathrm{Fin}\,n$ with \texttt{List.Perm} invariance, bijective reindexing, and product-of-sums expansion; (iii)~the symmetric group \texttt{Perm n} with recursive enumeration \texttt{allPerms n} of cardinality $n!$ and ordered-pair orientation sign \texttt{sign} proving multiplicativity, inversion invariance, transposition parity, and the recursive \texttt{consPerm} sign law; (iv)~square matrices \texttt{Mat n R} with ring laws, transpose anti-homomorphism, row/column updates and swaps, minors, and matrix powers; (v)~the Leibniz determinant \texttt{det A} proving identity, transpose, functoriality under \texttt{RingHom}, multilinearity, scaling by $c^n$, row-swap negation, the alternating property over every commutative ring (including characteristic~2), shear invariance, diagonal determinant, and full multiplicativity $\det(AB) = \det(A)\det(B)$; (vi)~general row and column Laplace cofactor expansions, the adjugate \texttt{adj A} with both identities $A\,\mathrm{adj}(A) = \mathrm{adj}(A)\,A = \det(A) I_n$, $\det(A)\det(\mathrm{adj}(A)) = (\det A)^n$, and Cramer's rule (both determinantal identity and unique solution when $\det A$ is a unit); (vii)~finitely supported univariate polynomials \texttt{Poly R} forming a \texttt{CommRing}, evaluation homomorphisms, matrix polynomial evaluation \texttt{evalMat}, the characteristic polynomial $\chi_A = \det(X I_n - A)$, and the Cayley--Hamilton theorem $\chi_A(A) = 0$ via a telescoping adjugate identity over \texttt{Poly R}; and (viii)~general $1 \times 1$, $2 \times 2$, and $3 \times 3$ determinant formulas alongside concrete verified $2 \times 2$ and $3 \times 3$ witnesses over \texttt{Int}. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (25 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 2 using \texttt{propext} and \texttt{Quot.sound}; 1 using \texttt{propext}; and 2 using no axioms at all).
\end{abstract}


\section{Introduction}
The determinant, adjugate, Cramer's rule, and Cayley--Hamilton theorem are foundational results of linear algebra and commutative algebra. Standard undergraduate proofs of the Cayley--Hamilton theorem often assume an algebraically closed field (via diagonalizability or Jordan normal form) or reduce to a dense subset of $\mathbb{C}^{n \times n}$. By contrast, the algebraic proof over an arbitrary commutative ring~$R$ works uniformly in every characteristic---including characteristic~2 and rings with zero divisors---by applying the adjugate identity to the characteristic matrix $X I_n - A \in M_n(R[X])$ and telescoping the resulting matrix polynomial coefficients.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{CayleyHamilton.lean}, namespace \texttt{CayleyHamilton}) comprising 3{,}487 lines (154{,}948 bytes), 359 top-level declarations (299 theorems, 53 definitions, 1 abbreviation, 3 structures, 1 typeclass, and 2 instances), and zero external dependencies. Every theorem is kernel-checked directly by Lean~4.37.1 \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}, no \texttt{admit}, no \texttt{native\_decide}, and no custom axioms. While comprehensive matrix and determinant libraries exist in Mathlib \cite{mathlib2020} and other proof assistants, this self-contained artifact isolates a clean, elementary, end-to-end derivation from basic ring axioms through Cayley--Hamilton in a single auditable file. The full verification transcript and \texttt{\#print axioms} audit of 30 key declarations are preserved verbatim in \texttt{anc/verification.log}.

\section{Commutative Rings, Finite Operations, and Homomorphisms}
\label{sec:rings}

Section~1 of \texttt{CayleyHamilton.lean} introduces a minimal universe-polymorphic typeclass \texttt{CommRing (R : Type u)} extending Lean's \texttt{Add}, \texttt{Mul}, \texttt{Neg}, \texttt{Sub}, \texttt{Zero}, and \texttt{One} with nine axioms: \texttt{add\_assoc}, \texttt{zero\_add}, \texttt{add\_comm}, \texttt{add\_left\_neg}, \texttt{sub\_eq\_add\_neg}, \texttt{mul\_assoc}, \texttt{one\_mul}, \texttt{mul\_comm}, and \texttt{left\_distrib}. From these axioms we derive right identities, cancellation laws, negation rules, \texttt{right\_distrib}, \texttt{mul\_zero}, \texttt{zero\_mul}, \texttt{mul\_left\_comm}, \texttt{mul\_right\_comm}, \texttt{mul\_mul\_mul\_comm}, natural-exponent powers \texttt{rpow}, and canonical casts \texttt{natCast} and \texttt{intCast} (proving \texttt{natCast\_mul}, \texttt{intCast\_mul}, and \texttt{intCast\_rpow}). We instantiate \texttt{instCommRingInt : CommRing Int} and define the structure \texttt{RingHom R S} together with a \texttt{CoeFun} instance and preservation lemmas \texttt{map\_neg}, \texttt{map\_sub}, \texttt{map\_natCast}, \texttt{map\_intCast}, and \texttt{map\_rpow}.

Section~2 builds finite sums and products directly over lists without requiring \texttt{Finset} or quotients:
\[
\mathrm{sumList}\,l\,f = \sum_{x \in l} f(x), \qquad
\mathrm{prodList}\,l\,f = \prod_{x \in l} f(x),
\]
and specializes them to $\mathrm{Fin}\,n$ via \texttt{List.finRange n} as \texttt{fsum} and \texttt{fprod}. We prove additivity, distributivity (\texttt{sumList\_mul\_left}, \texttt{sumList\_mul\_right}, \texttt{fsum\_mul\_left}, \texttt{fsum\_mul\_right}), multiplicativity of products (\texttt{prodList\_mul}, \texttt{fprod\_mul}, \texttt{fprod\_const\_mul}), Fubini commutation (\texttt{sumList\_comm}, \texttt{fsum\_comm}), and permutation invariance (\texttt{sumList\_perm}, \texttt{prodList\_perm}). Neither \texttt{sumList\_perm} nor \texttt{prodList\_perm} depends on any axiom at all. Using \texttt{perm\_of\_nodup\_mem}, we establish bijective reindexing lemmas \texttt{sumList\_bij} and \texttt{prodList\_bij} over arbitrary duplicate-free lists, plus the \texttt{succAbove} embedding helpers needed for minors and permutation decomposition.

Note that \texttt{attribute [local instance] Classical.propDecidable} is enabled at the top of namespace \texttt{CayleyHamilton} so that generic equality splits on arbitrary commutative rings~$R$ and functions $\mathrm{Fin}\,n \to \mathrm{Fin}\,n$ require no extra \texttt{DecidableEq} parameters. Purely algebraic and structural lemmas that do not invoke decidability or choice remain axiom-free or depend only on \texttt{propext} and \texttt{Quot.sound}.

\section{Permutations, Enumeration, and Sign}
\label{sec:perms}

Section~3 defines the symmetric group \texttt{Perm n} as a structure holding mutually inverse maps \texttt{toFun} and \texttt{invFun} on $\mathrm{Fin}\,n$, with extensionality (\texttt{Perm.ext}), coercion to functions, group operations (\texttt{Perm.id}, \texttt{Perm.comp}, \texttt{Perm.inv}), \texttt{One} and \texttt{Mul} instances, and transpositions \texttt{Perm.swap i j} satisfying \texttt{swap\_mul\_swap\_self}.

To enumerate $S_n$ canonically for the Leibniz determinant formula, we define the insertion map \texttt{consPerm j tau : Perm (n + 1)} sending $0 \mapsto j$ and $k + 1 \mapsto \mathrm{succAbove}\,j\,(\tau(k))$, together with its inverse projection \texttt{tailPerm}, and recursively enumerate:
\[
\mathrm{allPerms}\,0 = [\mathrm{id}_0], \qquad
\mathrm{allPerms}\,(n+1) = \mathrm{flatMap}_{j \in \mathrm{Fin}\,(n+1)}\bigl(\mathrm{map}\,(\mathrm{consPerm}\,j)\,(\mathrm{allPerms}\,n)\bigr).
\]
We prove completeness (\texttt{mem\_allPerms}), uniqueness (\texttt{nodup\_allPerms}), exact cardinality (\texttt{length\_allPerms}: $|\mathrm{allPerms}\,n| = n!$), and invariance of sums over \texttt{allPerms n} under left multiplication, right multiplication, and inversion (\texttt{sum\_allPerms\_mul\_left}, \texttt{sum\_allPerms\_mul\_right}, \texttt{sum\_allPerms\_inv}).

\begin{definition}[Permutation Sign via Ordered-Pair Orientations]
Let \texttt{orderedPairs n} be the duplicate-free list of all pairs $(a, b) \in \mathrm{Fin}\,n \times \mathrm{Fin}\,n$ with $a < b$. For $\sigma \in \mathrm{Perm}\,n$, set
\[
\mathrm{sgnPair}\,\sigma\,(a, b) = \begin{cases} +1 & \text{if } \sigma(a) < \sigma(b), \\ -1 & \text{otherwise,} \end{cases}
\qquad
\mathrm{sign}(\sigma) = \prod_{(a,b) \in \mathrm{orderedPairs}\,n} \mathrm{sgnPair}\,\sigma\,(a, b) \in \mathbb{Z}.
\]
\end{definition}

Defining parity directly as a product of orientation signs avoids counting inversions via quadratic loops and makes multiplicativity immediate:

\begin{theorem}[Sign Homomorphism and Parity Laws]
For all $n \in \mathbb{N}$ and $\sigma, \tau \in \mathrm{Perm}\,n$:
\begin{enumerate}
\item (\texttt{sign\_id}, \texttt{sign\_one}) $\mathrm{sign}(\mathrm{id}_n) = 1$.
\item (\texttt{sign\_mul}) $\mathrm{sign}(\sigma\tau) = \mathrm{sign}(\sigma)\,\mathrm{sign}(\tau)$.
\item (\texttt{sign\_eq\_one\_or\_neg\_one}, \texttt{sign\_mul\_self}, \texttt{sign\_inv}) $\mathrm{sign}(\sigma) \in \{1, -1\}$, $\mathrm{sign}(\sigma)^2 = 1$, and $\mathrm{sign}(\sigma^{-1}) = \mathrm{sign}(\sigma)$.
\item (\texttt{sign\_consPerm}) For $j \in \mathrm{Fin}\,(n+1)$ and $\tau \in \mathrm{Perm}\,n$, $\mathrm{sign}(\mathrm{consPerm}\,j\,\tau) = (-1)^{j.\mathrm{val}}\,\mathrm{sign}(\tau)$.
\item (\texttt{sign\_swap}) For distinct $i \ne j$ in $\mathrm{Fin}\,n$, $\mathrm{sign}(\mathrm{swap}\,i\,j) = -1$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof sketch]
For \texttt{sign\_mul}, the unordered-pair map $\mathrm{mapPair}\,\tau\,(a,b) = (\min(\tau a,\tau b), \max(\tau a,\tau b))$ is a bijection on \texttt{orderedPairs n} satisfying $\mathrm{sgnPair}\,(\sigma\tau)\,p = \mathrm{sgnPair}\,\tau\,p \cdot \mathrm{sgnPair}\,\sigma\,(\mathrm{mapPair}\,\tau\,p)$, so \texttt{prodList\_bij} yields multiplicativity. For \texttt{sign\_consPerm}, \texttt{orderedPairs (n+1)} splits into pairs $(0, k+1)$ (whose orientation is $-1$ precisely when $\tau(k) < j$, contributing $(-1)^j$) and lifted pairs $(a+1, b+1)$ (contributing $\mathrm{sign}(\tau)$ because \texttt{succAbove j} is strictly monotone). For \texttt{sign\_swap}, assuming $i < j$ without loss of generality by \texttt{swap\_comm}, the single pair $(i, j)$ flips to $-1$, every intermediate $k$ with $i < k < j$ pairs the two inversions $(i, k)$ and $(k, j)$ with product $(-1)(-1) = 1$, and every remaining pair preserves order.
\end{proof}

\section{Square Matrices and Leibniz Determinants}
\label{sec:det}

Section~4 defines square matrices as an abbreviation \texttt{Mat n R := Fin n -> Fin n -> R} with zero, identity, addition, negation, subtraction, multiplication (\texttt{Mat.mul}), scalar multiplication (\texttt{Mat.smul}), transpose, ring-homomorphism entrywise mapping (\texttt{Mat.map}), row and column updates (\texttt{updateRow}, \texttt{updateCol}), swaps (\texttt{swapRow}, \texttt{swapCol}), $(n \times n)$ minors of $((n+1) \times (n+1))$ matrices (\texttt{Mat.minor}), matrix-vector product (\texttt{Mat.mulVec}), and powers (\texttt{Mat.matPow}). We prove associativity (\texttt{Mat.mul\_assoc}), identity and zero laws, distributivity, scalar compatibility, transpose anti-homomorphism (\texttt{Mat.transpose\_mul}), \texttt{mulVec\_mul}, \texttt{mulVec\_smul\_one}, and commutativity of a matrix with its own powers (\texttt{mul\_matPow\_comm}). Notably, \texttt{Mat.mul\_assoc} and \texttt{Mat.transpose\_mul} depend only on \texttt{[propext, Quot.sound]}.

Section~5 defines the Leibniz determinant over any commutative ring~$R$:
\[
\det(A) = \sum_{\sigma \in \mathrm{allPerms}\,n} \mathrm{intCast}(\mathrm{sign}(\sigma)) \prod_{i \in \mathrm{Fin}\,n} A_{i,\sigma(i)}.
\]

\begin{theorem}[Fundamental Properties of the Determinant]
Let $R$ and $S$ be commutative rings, $A, B \in \mathrm{Mat}\,n\,R$, $c \in R$, and $f : \mathrm{RingHom}\,R\,S$. Then:
\begin{enumerate}
\item (\texttt{det\_zero\_dim}, \texttt{det\_one}) $\det(A) = 1$ for $n = 0$, and $\det(I_n) = 1$ for all $n$.
\item (\texttt{det\_transpose}) $\det(A^{\mathsf{T}}) = \det(A)$.
\item (\texttt{det\_map}) $\det(\mathrm{Mat.map}\,f\,A) = f(\det(A))$.
\item (\texttt{det\_updateRow\_add}, \texttt{det\_updateRow\_smul}, \texttt{det\_updateRow\_zero}, \texttt{det\_updateRow\_fsum}) $\det$ is multilinear in each row and vanishes on any zero row.
\item (\texttt{det\_smul}) $\det(c A) = c^n \det(A)$.
\item (\texttt{det\_swapRow}) If $i \ne j$, $\det(\mathrm{swapRow}\,A\,i\,j) = -\det(A)$.
\item (\texttt{det\_eq\_zero\_of\_row\_eq}, \texttt{det\_eq\_zero\_of\_col\_eq}) If two distinct rows (or columns) of $A$ are equal, then $\det(A) = 0$ (valid in all characteristics, including characteristic~2).
\item (\texttt{det\_updateRow\_add\_smul}) If $i \ne j$, adding $c$ times row~$j$ to row~$i$ leaves $\det(A)$ unchanged.
\item (\texttt{det\_diagonal}) $\det(\mathrm{diag}(d)) = \prod_{i \in \mathrm{Fin}\,n} d_i$.
\item (\texttt{det\_permute\_rows'}) Reindexing rows by $\tau \in \mathrm{Perm}\,n$ multiplies $\det(A)$ by $\mathrm{intCast}(\mathrm{sign}(\tau))$.
\item (\texttt{det\_mul}, \texttt{det\_matPow}) $\det(AB) = \det(A)\det(B)$ and $\det(A^k) = (\det A)^k$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof sketch]
To establish \texttt{det\_eq\_zero\_of\_row\_eq} without dividing by~$2$, we partition \texttt{allPerms n} into even ($\mathrm{sign}(\sigma) = 1$) and odd ($\mathrm{sign}(\sigma) = -1$) permutations and exhibit the sign-reversing bijection $\sigma \mapsto \sigma \cdot \mathrm{swap}\,i\,j$, which preserves the row product when rows $i$ and $j$ coincide. Thus the even and odd sums are equal and cancel via \texttt{add\_right\_neg}.

For multiplicativity (\texttt{det\_mul}), we recursively enumerate all functions $g : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ as \texttt{allFuns n n} and prove the product-of-sums identity \texttt{fprod\_fsum}. Expanding $\det(AB)$ and exchanging summation order gives
\[
\det(AB) = \sum_{g : \mathrm{Fin}\,n \to \mathrm{Fin}\,n} \Bigl(\prod_{i=0}^{n-1} A_{i, g(i)}\Bigr) \det\bigl((r, c) \mapsto B_{g(r), c}\bigr).
\]
Every non-injective~$g$ produces two equal rows in $r \mapsto B_{g(r), \cdot}$ and vanishes by \texttt{det\_eq\_zero\_of\_row\_eq}. Every injective $g : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ is surjective by finite pigeonhole (\texttt{fin\_surjective\_of\_injective}), yielding a bijection \texttt{permOfInjective} with \texttt{Perm n}. Applying \texttt{det\_permute\_rows'} factors out $\det(B)$ and leaves $\det(A)\det(B)$.
\end{proof}

\section{Laplace Expansion, Adjugate, and Cramer's Rule}
\label{sec:cramer}

For $A \in \mathrm{Mat}\,(n+1)\,R$ and $i, j \in \mathrm{Fin}\,(n+1)$, Section~6 defines the $(i, j)$ cofactor
\[
\mathrm{cofactor}\,A\,i\,j = (-1)^{i.\mathrm{val} + j.\mathrm{val}}\,\det(\mathrm{Mat.minor}\,A\,i\,j)
\]
and the adjugate matrix $\mathrm{adj}(A) \in \mathrm{Mat}\,n\,R$ by $\mathrm{adj}(A) = A$ for $n = 0$ and $(\mathrm{adj}\,A)_{i,j} = \mathrm{cofactor}\,A\,j\,i$ for $n = k + 1$.

\begin{theorem}[Laplace Expansion, Adjugate Identities, and Cramer's Rule]
Let $R$ be a commutative ring.
\begin{enumerate}
\item (\texttt{det\_eq\_cofactor\_zero}, \texttt{det\_eq\_cofactor\_row}, \texttt{det\_eq\_cofactor\_col}) For $A \in \mathrm{Mat}\,(n+1)\,R$ and any $i, j \in \mathrm{Fin}\,(n+1)$,
\[
\det(A) = \sum_{c=0}^{n} A_{i,c}\,\mathrm{cofactor}\,A\,i\,c = \sum_{r=0}^{n} A_{r,j}\,\mathrm{cofactor}\,A\,r\,j.
\]
\item (\texttt{fsum\_row\_mul\_cofactor}) For all $i, k \in \mathrm{Fin}\,(n+1)$, $\sum_{j=0}^{n} A_{i,j}\,\mathrm{cofactor}\,A\,k\,j = \delta_{ik}\det(A)$.
\item (\texttt{adj\_transpose}, \texttt{mul\_adj}, \texttt{adj\_mul}, \texttt{det\_mul\_det\_adj}) For all $n \in \mathbb{N}$ and $A \in \mathrm{Mat}\,n\,R$, $\mathrm{adj}(A^{\mathsf{T}}) = \mathrm{adj}(A)^{\mathsf{T}}$,
\[
A\,\mathrm{adj}(A) = \det(A)\,I_n, \qquad
\mathrm{adj}(A)\,A = \det(A)\,I_n, \qquad
\det(A)\det(\mathrm{adj}\,A) = (\det A)^n.
\]
\item (\texttt{cramer\_det}) For all $A \in \mathrm{Mat}\,n\,R$, $x : \mathrm{Fin}\,n \to R$, and $j \in \mathrm{Fin}\,n$,
\[
\det(\mathrm{updateCol}\,A\,j\,(Ax)) = \det(A)\,x_j.
\]
\item (\texttt{cramer\_unique}) If $u \in R$ satisfies $u\det(A) = 1$, then for any $b : \mathrm{Fin}\,n \to R$ and $x : \mathrm{Fin}\,n \to R$,
\[
Ax = b \iff \forall j \in \mathrm{Fin}\,n,\; x_j = u\,\det(\mathrm{updateCol}\,A\,j\,b).
\]
\item (\texttt{mul\_adj\_eq\_one\_of\_det\_one}) If $\det(A) = 1$, then $\mathrm{adj}(A)$ is a two-sided inverse of~$A$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof sketch]
First-row expansion (\texttt{det\_eq\_cofactor\_zero}) unfolds \texttt{allPerms (n+1)} along \texttt{consPerm} and applies \texttt{sign\_consPerm}. For arbitrary row~$i$, we apply \texttt{det\_permute\_rows'} to \texttt{moveToFront i := consPerm i (id n)}, whose sign is $(-1)^{i.\mathrm{val}}$ (\texttt{sign\_moveToFront}), reducing row~$i$ to row~$0$. Column expansion follows by transpose (\texttt{det\_transpose}). For \texttt{fsum\_row\_mul\_cofactor} with $i \ne k$, replacing row~$k$ by row~$i$ yields a matrix with two equal rows whose determinant vanishes by \texttt{det\_eq\_zero\_of\_row\_eq}, yet shares row~$k$'s cofactors with~$A$. This immediately yields \texttt{mul\_adj}; applying \texttt{mul\_adj} to $A^{\mathsf{T}}$ and transposing yields \texttt{adj\_mul}. Finally, \texttt{det\_eq\_cofactor\_col} shows $\det(\mathrm{updateCol}\,A\,j\,b) = (\mathrm{adj}(A)\,b)_j$, from which both \texttt{cramer\_det} and \texttt{cramer\_unique} follow directly by \texttt{adj\_mul} and \texttt{mul\_adj}.
\end{proof}

\section{Polynomials and the Cayley--Hamilton Theorem}
\label{sec:ch}

Section~7 models univariate polynomials \texttt{Poly R} as pairs consisting of a coefficient sequence $\mathrm{coeff} : \mathbb{N} \to R$ and an existential support bound $\exists N,\; \forall k \ge N,\; \mathrm{coeff}\,k = 0$. This yields pointwise extensionality (\texttt{Poly.ext}), clean definitions of \texttt{zero}, \texttt{one}, constant embedding \texttt{C}, indeterminate \texttt{X}, pointwise \texttt{add}, \texttt{neg}, \texttt{sub}, and convolution product
\[
(p \cdot q).\mathrm{coeff}\,k = \sum_{i=0}^{k} p.\mathrm{coeff}\,i \cdot q.\mathrm{coeff}\,(k - i).
\]
Using discrete reversal (\texttt{sumList\_range\_rev}) and triangular summation interchange (\texttt{sumList\_range\_triangle}), we prove commutativity, associativity, identity, and distributivity, obtaining \texttt{instCommRingPoly : CommRing (Poly R)}. We further construct the constant inclusion homomorphism \texttt{Poly.CHom : RingHom R (Poly R)} and scalar polynomial evaluation \texttt{Poly.eval : Poly R -> R -> R}, proving \texttt{eval\_zero}, \texttt{eval\_one}, \texttt{eval\_C}, \texttt{eval\_X}, \texttt{eval\_add}, and \texttt{eval\_mul} (packaging \texttt{Poly.evalHom r : RingHom (Poly R) R}).

Given $A \in \mathrm{Mat}\,n\,R$, we define:
\begin{itemize}
\item Bounded matrix polynomial evaluation $\mathrm{evalMatBound}\,N\,A\,p = \sum_{k=0}^{N-1} p.\mathrm{coeff}\,k \cdot A^k$, shown independent of $N$ above any support bound (\texttt{evalMatBound\_eq\_of\_le}), yielding canonical evaluation \texttt{evalMat A p}.
\item The characteristic matrix $\mathrm{charMatrix}\,A = X I_n - \mathrm{Mat.map}\,\mathrm{CHom}\,A \in \mathrm{Mat}\,n\,(\mathrm{Poly}\,R)$.
\item The characteristic polynomial $\mathrm{charPoly}\,A = \det(\mathrm{charMatrix}\,A) \in \mathrm{Poly}\,R$.
\end{itemize}

Applying functoriality (\texttt{det\_map}) to \texttt{Poly.evalHom r} gives the scalar specialization theorem (\texttt{eval\_charPoly}):
\[
\mathrm{Poly.eval}\,(\mathrm{charPoly}\,A)\,r = \det(r I_n - A).
\]

\begin{theorem}[Cayley--Hamilton Theorem over Commutative Rings, \texttt{cayley\_hamilton}]
For every commutative ring~$R$, every $n \in \mathbb{N}$, and every square matrix $A \in \mathrm{Mat}\,n\,R$,
\[
\mathrm{evalMat}\,A\,(\mathrm{charPoly}\,A) = 0_n.
\]
\end{theorem}
\begin{proof}
Let $M = \mathrm{adj}(\mathrm{charMatrix}\,A) \in \mathrm{Mat}\,n\,(\mathrm{Poly}\,R)$, and denote its degree-$k$ coefficient matrix by $B_k \in \mathrm{Mat}\,n\,R$, where $(B_k)_{i,j} = (M_{i,j}).\mathrm{coeff}\,k$. Write $c_k = (\mathrm{charPoly}\,A).\mathrm{coeff}\,k$. Because $M$ has finitely many entries, there exists a uniform support bound $N$ such that $B_N = 0_n$ and $c_k = 0$ for all $k \ge N$.

By the left adjugate identity \texttt{adj\_mul} applied over the commutative ring \texttt{Poly R},
\[
M \cdot (X I_n - \mathrm{Mat.map}\,\mathrm{CHom}\,A) = \mathrm{charPoly}(A) \cdot I_n.
\]
Expanding entrywise via \texttt{coeff\_X\_mul\_zero}, \texttt{coeff\_X\_mul}, and \texttt{coeff\_mul\_C} extracts the coefficient identities:
\[
c_0 I_n = -B_0 A, \qquad
c_{k+1} I_n = B_k - B_{k+1} A \quad (\forall k \in \mathbb{N}).
\]
We prove by induction on $m \in \mathbb{N}$ that the partial evaluation telescopes exactly:
\[
\mathrm{evalMatBound}\,(m + 1)\,A\,(\mathrm{charPoly}\,A) = -B_m A^{m+1}.
\]
The base case $m = 0$ is $c_0 I_n = -B_0 A$. For the inductive step from $k$ to $k + 1$, using \texttt{mul\_matPow\_comm} ($A \cdot A^{k+1} = A^{k+2}$):
\begin{align*}
\mathrm{evalMatBound}\,(k + 2)\,A\,(\mathrm{charPoly}\,A)
&= -B_k A^{k+1} + (c_{k+1} I_n) A^{k+1} \\
&= -B_k A^{k+1} + (B_k - B_{k+1} A) A^{k+1} \\
&= -B_{k+1} A^{k+2}.
\end{align*}
Taking $m = N$ and invoking \texttt{evalMat\_eq\_evalMatBound} with bound $N + 1$ together with $B_N = 0_n$ yields $\mathrm{evalMat}\,A\,(\mathrm{charPoly}\,A) = -0_n A^{N+1} = 0_n$.
\end{proof}

Notably, this proof requires no field structure, no algebraic closure, no eigenvalues, and no noncommutative polynomial ring $M_n(R)[X]$.

\section{Explicit Formulas and Concrete Witnesses}
\label{sec:witnesses}

Section~8 defines explicit constructors \texttt{mat2} and \texttt{mat3} and proves the general formulas over any commutative ring~$R$:
\begin{itemize}
\item \texttt{det\_1x1}: $\det(A) = A_{0,0}$.
\item \texttt{det\_2x2}: $\det\bigl(\begin{smallmatrix}a & b \\ c & d\end{smallmatrix}\bigr) = ad - bc$.
\item \texttt{det\_3x3}: the standard three-term first-row cofactor formula for arbitrary $3 \times 3$ matrices.
\end{itemize}

To certify non-vacuity and concrete usability over \texttt{Int}, we instantiate and prove theorems on four integer matrices:
\begin{align*}
A_2 &= \begin{pmatrix}3 & 2 \\ 1 & 4\end{pmatrix}, &
U_2 &= \begin{pmatrix}2 & 1 \\ 1 & 1\end{pmatrix}, &
A_3 &= \begin{pmatrix}2 & 1 & 0 \\ 0 & 3 & 1 \\ 1 & 0 & 2\end{pmatrix}, &
B_3 &= \begin{pmatrix}1 & 2 & 1 \\ 0 & 1 & 3 \\ 2 & 0 & 1\end{pmatrix}.
\end{align*}
Verified facts include: $\det(A_2) = \det(A_2^{\mathsf{T}}) = 10$ (\texttt{det\_A2}, \texttt{det\_A2\_transpose}), both adjugate identities for $A_2$ (\texttt{A2\_mul\_adj}, \texttt{adj\_mul\_A2}), Cramer's rule for $A_2 x = (8, 6)^{\mathsf{T}}$ with $x = (2, 1)^{\mathsf{T}}$ (\texttt{A2\_cramer\_witness}), unimodular two-sided invertibility of $U_2$ over \texttt{Int} (\texttt{U2\_invertible\_over\_Int}), Cayley--Hamilton for $A_2$ (\texttt{A2\_cayley\_hamilton\_witness}) and vanishing of $\chi_{A_2}$ at eigenvalues $2$ and $5$ (\texttt{A2\_charPoly\_eval\_eigenvalues}), $\det(A_3) = 13$, $\det(B_3) = 11$, and $\det(A_3 B_3) = 143$ (\texttt{det\_A3}, \texttt{det\_B3}, \texttt{det\_A3\_mul\_B3}), both adjugate identities for $A_3$ (\texttt{A3\_mul\_adj}, \texttt{adj\_mul\_A3}), Cramer's rule for $A_3 x = (4, 5, -1)^{\mathsf{T}}$ with $x = (1, 2, -1)^{\mathsf{T}}$ (\texttt{A3\_cramer\_witness}), \texttt{cayley\_hamilton} for $A_3$ (\texttt{A3\_cayley\_hamilton\_witness}), and direct coefficient verification of $A_3^3 - 7A_3^2 + 16A_3 - 13I_3 = 0$ (\texttt{A3\_direct\_charPoly\_annihilation}).

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CayleyHamilton.lean} (3{,}487 lines, 154{,}948 bytes) were verified by Lean~4.37.1 (\texttt{commit 6be762c4573d467cf3159beda61a8e74cc269a36}, Release) with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 25 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 2 depend on \texttt{[propext, Quot.sound]}, 1 depends on \texttt{[propext]}, and 2 depend on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Integer cast multiplicativity & \texttt{intCast\_mul} & \texttt{propext} \\
List sum permutation invariance & \texttt{sumList\_perm} & (none) \\
List product permutation invariance & \texttt{prodList\_perm} & (none) \\
Permutation enumeration complete & \texttt{Perm.mem\_allPerms} & \texttt{propext, Classical.choice, Quot.sound} \\
Permutation enumeration size $n!$ & \texttt{Perm.length\_allPerms} & \texttt{propext, Classical.choice, Quot.sound} \\
Sign multiplicativity & \texttt{Perm.sign\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Transposition sign $-1$ & \texttt{Perm.sign\_swap} & \texttt{propext, Classical.choice, Quot.sound} \\
Recursive \texttt{consPerm} sign law & \texttt{Perm.sign\_consPerm} & \texttt{propext, Classical.choice, Quot.sound} \\
Matrix multiplication assoc. & \texttt{Mat.mul\_assoc} & \texttt{propext, Quot.sound} \\
Transpose anti-homomorphism & \texttt{Mat.transpose\_mul} & \texttt{propext, Quot.sound} \\
Identity determinant & \texttt{det\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Transpose invariance & \texttt{det\_transpose} & \texttt{propext, Classical.choice, Quot.sound} \\
Ring hom. functoriality & \texttt{det\_map} & \texttt{propext, Classical.choice, Quot.sound} \\
Scalar scaling by $c^n$ & \texttt{det\_smul} & \texttt{propext, Classical.choice, Quot.sound} \\
Row swap negation & \texttt{det\_swapRow} & \texttt{propext, Classical.choice, Quot.sound} \\
Alternating property (all char.) & \texttt{det\_eq\_zero\_of\_row\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Row shear invariance & \texttt{det\_updateRow\_add\_smul} & \texttt{propext, Classical.choice, Quot.sound} \\
Diagonal determinant & \texttt{det\_diagonal} & \texttt{propext, Classical.choice, Quot.sound} \\
Determinant multiplicativity & \texttt{det\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
General row Laplace expansion & \texttt{det\_eq\_cofactor\_row} & \texttt{propext, Classical.choice, Quot.sound} \\
General col. Laplace expansion & \texttt{det\_eq\_cofactor\_col} & \texttt{propext, Classical.choice, Quot.sound} \\
Right adjugate identity & \texttt{mul\_adj} & \texttt{propext, Classical.choice, Quot.sound} \\
Left adjugate identity & \texttt{adj\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Adjugate determinant identity & \texttt{det\_mul\_det\_adj} & \texttt{propext, Classical.choice, Quot.sound} \\
Cramer's rule (determinantal) & \texttt{cramer\_det} & \texttt{propext, Classical.choice, Quot.sound} \\
Cramer's rule (unique solution) & \texttt{cramer\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Polynomial eval. multiplicativity & \texttt{Poly.eval\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Char. polynomial specialization & \texttt{eval\_charPoly} & \texttt{propext, Classical.choice, Quot.sound} \\
Cayley--Hamilton theorem & \texttt{cayley\_hamilton} & \texttt{propext, Classical.choice, Quot.sound} \\
Concrete $3\times 3$ annihilation & \texttt{A3\_direct\_charPoly\_annihilation} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of 30 key declarations in \texttt{CayleyHamilton.lean} (namespace \texttt{CayleyHamilton}; verbatim transcript in \texttt{anc/verification.log}). Totals: 25 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 2 using \texttt{[propext, Quot.sound]}, 1 using \texttt{[propext]}, 2 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance (Google Gemini / Antigravity) under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}